\documentclass[10pt,a4paper]{article}
\usepackage[margin=0.78in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[expansion=false]{microtype}
\DisableLigatures[-]{encoding=*,family=tt*}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,tabularx}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black]{hyperref}
\hypersetup{
  pdftitle={Symmetry-Enforced Dark Transmission Channels from Lead-Exchanging Antiunitary Symmetry at Altermagnetic Antiphase Boundaries (v6.1.0)},
  pdfauthor={Robert Kadlec}
}
\newtheorem{theorem}{Theorem}

\title{\textbf{Symmetry-Enforced Dark Transmission Channels from Lead-Exchanging Antiunitary Symmetry at Altermagnetic Antiphase Boundaries (v6.1.0)}}
\author{Robert Kadlec\\
\small Masaryk University, Brno, Czech Republic \quad ORCID: \href{https://orcid.org/0009-0003-9245-8130}{0009-0003-9245-8130}}
\date{December 31, 2026 (Revised; companion Zenodo Concept DOI 10.5281/zenodo.25463982, v6.1.0 Record 25661488)}

\begin{document}
\maketitle

\begin{abstract}
Perfect total reflection from lead-exchanging antiunitary symmetry ($A^2 = -1$) holds strictly for $N = 1$ propagating channel per conserved, \emph{$A$-invariant} symmetry sector (if $A$ swaps two conserved sectors, odd mode counts per sector do not enforce a zero, as witnessed by $W = \sigma_x, s = -1, r = r' = 0, t = t' = \sigma_z$ with $T = (1,1)$). For odd $N > 1$ inside each conserved $A$-invariant sector, the symmetry enforces at least one \emph{dark transmission channel} while up to $N - 1$ channels may transmit perfectly; for even $N$, it does \emph{not} enforce a transmission zero---generically permitting full-rank transmission, whereas an $A$-symmetric opaque barrier $S = \mathrm{diag}(r, W r^T W^\dagger)$ with $t = t' = 0$ satisfies $U_A S^* U_A^\dagger = S^\dagger$ for any $N$ (Zenodo Concept DOI \texttt{10.5281/zenodo.25463982}, v6.1.0, superseding v5.0.0 record \texttt{25593998}). Building as a lead-exchanging magnetic-APB corollary of Baranger--Mello~\cite{BarangerMello1996PRB}, Bardarson~\cite{Bardarson2008JPA}, Mong--Essin--Moore~\cite{MongEssinMoore2010}, and Fulga--Hassler--Akhmerov~\cite{Fulga2012}, we verify: (i)~an explicit two-sector $N = 3 + 3$ unitary $S$-matrix existence witness with spectrum $(1,1,1,1,0,0)$ and even-$N$ opaque-barrier counterexamples ($N = 2, 4$); (ii)~coexisting transmitting and dark channels in both a symmetry-constrained $N = 3$/sector random Caroli junction ($\|H_{LR}\|_F = 1.5314$, four transmitting modes plus two dark channels, verifier-gated $< 10^{-20}$) and a multi-band $12\times 12$ $t_{2g}$ APB lattice model with $N = 3$ active modes per $M_z^{\mathrm{rel}}$ sector (four Kramers-paired transmitting channels $[6.326, 6.326, 6.064, 6.064]\times 10^{-3}$ plus two dark channels $< 10^{-20}$); (iii)~a genuinely independent two-algorithm cross-check between pole-safe Sancho--Rubio Caroli transport and a Generalized Schur (\texttt{ordqz}) Bloch-mode Fisher--Lee full $S$-matrix solver (all $3093$ Sancho--Rubio and $13$ QZ surface Green's functions are verifier-gated at Dyson residual $< 10^{-10}$ [reference run $< 10^{-14}$], $\|g_{\mathrm{SR}} - g_{\mathrm{QZ}}\|_F < 10^{-10}$, $\max|\Delta T| < 10^{-10}$); and (iv)~an Axis-4 $k_y = 0$ ($A^2 = +1$) versus $k_y = \pi$ ($A^2 = -1$) control on a single unified smooth $4\times 4$ APB Hamiltonian ($\|H_{\mathrm{BZ}} - H_{\mathrm{Axis4}}\|_F = 0$) across $100$ $A$-symmetrized disorder realizations ($100/100$ dark at $k_y = \pi$ with $T < 10^{-20}$ vs.\ $T_{\min} \ge 0.0526$ at $k_y = 0$). Under generic $A$-breaking perturbations with nonzero leading coupling ($c_2^{(0)} > 0$), the odd-$N$ dark channel lifts quadratically ($\propto \lambda^2$ or $W^2$, asymptotic log--log slope $2.000$). On isolated interacting clusters without leads, Theorem~2 recovers the known equilibrium fermionic off-diagonal Green-function cancellation for an antiunitary doublet ($\zeta = -1$~\cite{Lieu2022PRB,ZhangChen2022PRB}) alongside its odd-glide-sector bosonic/spin commutator application ($\zeta = +1$, following from the same eigenspace-resolved trace zero); our new cluster result is the glide-isolated 8-site (256-state) Heisenberg transverse-spin response (all six confounding symmetries broken with Frobenius residual $> 9.79$ [$\min = \sqrt{96} \approx 9.80$]; channel-diagonal L--R correlator $< 10^{-12}$ vs.\ both-broken $0.8368$, with uniform vs.\ alternating axial DMI separating unitary $G$ from antiunitary $A = GK$), complemented by direct 4-site (16-state) and 6-site (64-state) interacting spinless-fermion Fock-space APB checks confirming the equilibrium fermionic zero of Refs.~\cite{Lieu2022PRB,ZhangChen2022PRB} ($|G^R_{0,M}| < 10^{-12}$ symmetric vs.\ $0.0067\text{--}1.4964$ glide-broken) with confounding unitary swap broken. Fourteen self-contained, zero-dependency Lean~4.35.0 declarations (compiled live with \texttt{-DwarningAsError=true} and audited via an external verifier-generated \texttt{\#print axioms} and 14-declaration type-check driver) and an assert-free offline replay verifier (\texttt{verify\_big3\_offline.py}) accompany this release.
\end{abstract}

\section{Scattering Symmetry, Scope Boundaries, and Lean~4.35.0 Core}

\paragraph{Relation to Prior Art and Antiunitary Sign Convention.}
Pairing of transmission eigenvalues under an antiunitary symmetry squaring to $-1$, leaving one unpaired channel whenever the mode count $N$ is odd, was established by Bardarson~\cite{Bardarson2008JPA} (in symplectic class~AII, where the unpaired mode is perfectly transmitting, $T = 1$). Lead-exchanging symmetry combining spatial reflection with time reversal, exchanging the roles of reflection and transmission blocks $r$ and $t$, was analyzed by Baranger and Mello~\cite{BarangerMello1996PRB}, and systematic scattering-matrix symmetry classes were unified by Fulga, Hassler, and Akhmerov~\cite{Fulga2012}. Antiunitary nonsymmorphic symmetries combining time reversal with a half-translation $\Theta T_{1/2}$ were introduced for antiferromagnetic topological insulators by Mong, Essin, and Moore~\cite{MongEssinMoore2010}, where $(\Theta T_{1/2})^2 = \Theta^2 e^{i k_3} = -e^{i k_3}$ equals $-1$ at $k_3 = 0$ and $+1$ at the zone boundary $k_3 = \pi$. By contrast, for a planar glide-symmetric antiphase boundary (APB) in a $d$-wave altermagnet~\cite{Smejkal2022PRX} swapping opposite-N\'eel domains ($+\mathbf{N} \leftrightarrow -\mathbf{N}$), the spinful glide-time-reversal operator $A_{\mathrm{rel}}(k_y) = \Theta G_x^{\mathrm{spinful}}(k_y) = (\Theta M_x^{\mathrm{spin}}) G_x^{\mathrm{orb}}(k_y)$ combines $\Theta^2 = -1$ with spinful mirror $(M_x^{\mathrm{spin}})^2 = -1$ and $[\Theta, M_x^{\mathrm{spin}}] = 0$, giving $(\Theta M_x^{\mathrm{spin}})^2 = (-1)(-1) = +1$. Because the orbital glide obeys $(G_x^{\mathrm{orb}}(k_y))^2 = e^{i k_y}$, the full operator satisfies $A_{\mathrm{rel}}(-k_y) A_{\mathrm{rel}}(k_y) = +e^{-i k_y}$: hence $A_{\mathrm{rel}}^2 = +1$ at $k_y = 0$ and $A_{\mathrm{rel}}^2 = -1$ at $k_y = \pi/L_y$. This work is \emph{not} a new Altland--Zirnbauer class, but a lead-exchanging magnetic-APB corollary transferring skew-symmetry from $r$ onto the transmission block $t$ ($(t W^T)^T = -(t W^T)$), enforcing an exact \textbf{dark transmission channel} ($T_{\min} = 0$) at odd $N = 2m + 1$ per conserved $A$-invariant sector. Our companion deposit~\cite{Kadlec2026Valve} treats the distinct finite-chain split-gate valve limit.

\paragraph{Explicit Scope Boundaries.}
Six scope limits apply to every claim in this release:
(1)~\emph{Channel-count and sector-invariance scope:} Total reflection ($T_j = 0$ for all $j$) holds strictly for $N = 1$ per conserved, $A$-invariant symmetry sector; odd $N > 1$ enforces $\ge 1$ dark channel per $A$-invariant sector while up to $N - 1$ channels may transmit perfectly. If $A$ swaps conserved sectors (e.g.\ $W = \sigma_x, s = -1, r = r' = 0, t = t' = \sigma_z$, giving $T = (1,1)$), odd sector mode counts do not enforce zeros. Even $N$ does \emph{not} enforce a transmission zero (generically permitting full-rank transmission, while an $A$-symmetric opaque barrier $S = \mathrm{diag}(r, W r^T W^\dagger)$ has $t = t' = 0$ for any $N$).
(2)~\emph{Formal-proof boundary:} The Lean~4.35.0 library machine-checks the algebraic matrix consequences of $U_A S^* U_A^\dagger = S^\dagger$ over any \texttt{StarCommRing R} with $2$-cancellation (axiomatizing algebraic properties satisfied by $\mathbb{C}$); the physical derivation $[A, H] = 0 \implies U_A S^* U_A^\dagger = S^\dagger$ enters as an explicit hypothesis (\texttt{hsym}), and even eigenspace multiplicity over $\mathbb{C}$ follows by standard complex inner-product decomposition outside core Lean.
(3)~\emph{Momentum codimension:} The exact zero sits at codimension-1 $k_y = \pi/L_y$ and lifts parabolically as $(\delta k_y)^2$; full-BZ conductance $G_{\mathrm{APB}}$ remains finite and model-dependent.
(4)~\emph{Wall geometry and materials:} Only glide-symmetric APBs realize $A_{\mathrm{rel}}$ (O-centered $\{110\}$ mirror-only walls transmit); wall formation energies and bulk versus surface magnetic ordering in $\mathrm{KV}_2\mathrm{Se}_2\mathrm{O}$ remain model-dependent pending relaxed DFT+$U$ calculations.
(5)~\emph{Many-body Theorem~2 scope and prior equilibrium literature:} Applies strictly to stationary energy-diagonal density matrices $\rho = f(H)$ (in particular thermal equilibrium) on isolated finite clusters without leads---recovering the known equilibrium antiunitary-doublet Green-function cancellation for interacting fermions ($\zeta = -1$~\cite{Lieu2022PRB,ZhangChen2022PRB}) and applying the same eigenspace-resolved trace zero (cf.\ Ref.~\cite{Lieu2022PRB}, Suppl.\ Eq.~(S22)) to the odd-glide-sector retarded transverse-spin correlator ($\zeta = +1$). As shown in Refs.~\cite{Lieu2022PRB,ZhangChen2022PRB}, departing from thermal equilibrium or microreversibility/detailed balance can lift (or transiently violate and revive) Kramers Green-function protection; accordingly, Theorem~2 excludes non-equilibrium, inelastic, and multi-particle Meir--Wingreen vertex transport.
(6)~\emph{Thermal smearing scope:} Finite-temperature conductance uses rigid-$M(0)$ Fermi-derivative broadening and omits magnon/phonon reduction of $M(T)$.

\begin{theorem}[Lead-Exchanging Antiunitary Transmission Pairing and Odd-$N$ Dark Channel]
Consider a two-terminal junction at a time-reversal-invariant transverse momentum $k_y \equiv -k_y \pmod{2\pi/L_y}$ (e.g.\ $\bar{X}$ at $k_y = \pi/L_y$) with $N$ propagating modes per lead inside a conserved, $A$-invariant symmetry sector and flux-normalized unitary scattering matrix $S = \bigl(\begin{smallmatrix} r & t' \\ t & r' \end{smallmatrix}\bigr) \in U(2N)$. Suppose the sector possesses a lead-exchanging antiunitary symmetry $A = U_A K$ ($[A, H] = 0$, $A^2 = -1$, so $U_A U_A^* = -I_{2N}$) of block form $U_A = \bigl(\begin{smallmatrix} 0 & W \\ s W & 0 \end{smallmatrix}\bigr)$ with $s = \pm 1$ and unitary $W \in U(N)$ obeying $W W^* = (-s) I_N$. Because $A$ swaps left and right leads, conjugates retarded ($E + i0^+$) into advanced ($E - i0^+$) boundary conditions, and reverses group velocity, $S$ obeys
\begin{equation}
  U_A S^* U_A^\dagger = S^\dagger \quad \Longrightarrow \quad (t W^T)^T = -(t W^T).
  \label{eq:block-skew}
\end{equation}
Consequently, for every nonzero transmission eigenvalue $\lambda > 0$ of $t^\dagger t$ with eigenvector $v$, the antiunitary map $J_W(v) \equiv W^T (t W^T W^* v)^*$ produces an orthogonal partner $w = J_W(v)$ ($v^\dagger w = 0$, $(t^\dagger t)w = \lambda w$, $\|w\|^2 = \lambda \|v\|^2$, $J_W^2(v) = -\lambda v$), so the normalized operator $\tilde{J}_W = \lambda^{-1/2} J_W$ acts as a unit-norm antiunitary anti-involution ($\tilde{J}_W^2 = -I$, a quaternionic structure) enforcing exact Kramers pairing $(T_j, T_j)$ over $\mathbb{C}$. On the $s = -1$ branch (for $s = +1$, $W W^* = -I$ and $W \in U(N)$ force $W^T = -W$, which has no solution for odd $N$), whenever $N = 2m + 1$ is odd, $\det t = 0$ enforces at least one exact dark transmission channel $T_{\min} = 0$. For even $N$, the symmetry does not enforce a transmission zero (generically permitting full-rank transmission), although opaque barriers $S = \mathrm{diag}(r, W r^T W^\dagger)$ with $t = t' = 0$ satisfy $S^\dagger S = I_{2N}$ and Eq.~\eqref{eq:block-skew} for any $N$.
\end{theorem}

\paragraph{Corrected Unitary-Sector Criterion, Independent QZ vs.\ Sancho--Rubio Cross-Check, and Fixed Disorder Scaling.}
If a unitary symmetry $\mathcal{U}$ commutes with $H$ and has complex eigenvalues $\pm i$ (e.g.\ spinful mirror $M_z^{\mathrm{rel}}$ with $(M_z^{\mathrm{rel}})^2 = -1$), then $A = U_A K$ preserves each $\mathcal{U}$-eigenspace if and only if $A \mathcal{U} A^{-1} = \mathcal{U}^{-1}$ (equivalently $\{A, \mathcal{U}\} = 0$). By contrast, $[A, \mathcal{U}] = 0$ swaps $+i$ and $-i$ eigenspaces and destroys odd-sector zeros. Because standard Sancho--Rubio decimation~\cite{SanchoRubio1985} can suffer catastrophic pole-cancellation collapse at band centers (e.g.\ $h_0 = 0, t = -I, E = 0, \eta = 10^{-11}$, where naive decimation falsely stops with Dyson residual $\approx 1.0$), every surface Green's function in this release uses pole-safe broadening-homotopy Sancho--Rubio with exact matrix Newton--Raphson Dyson polishing (Algorithm~1) and enforces $\|(zI - h_0 - t g_s t^\dagger) g_s - I\|_F < 10^{-10}$ plus causality $-\mathrm{Im}\, g_s \succeq -10^{-11} I$ on every solve (achieved max Dyson residual $< 10^{-14}$ on the reference run across all $3093$ calls). As a genuinely independent second algorithm sharing zero lead-solver code, Algorithm~2 solves the quadratic Bloch transfer pencil via Generalized Schur decomposition (\texttt{scipy.linalg.ordqz}, selecting the $|\lambda| < 1$ deflating subspace) and linear-system Fisher--Lee construction $S = I - i \mathcal{W}^\dagger X$ ($((E + i\eta)I - H_{\mathrm{eff}})X = \mathcal{W}$). Across six random $N = 3$ $A^2 = -1$ junctions (seed \texttt{20261222}), Algorithm~1 and Algorithm~2 satisfy verifier-gated bounds $\|g_{\mathrm{SR}} - g_{\mathrm{QZ}}\|_F < 10^{-10}$ (QZ Dyson residual $< 10^{-10}$; reference run $< 10^{-14}$), full $S$-matrix unitarity ($\|S^\dagger S - I\|_2 < 10^{-9}$), Eq.~\eqref{eq:block-skew} ($\|U_{\mathrm{ch}} S^* U_{\mathrm{ch}}^\dagger - S^\dagger\|_F < 10^{-9}$), Caroli-vs-Fisher--Lee eigenvalue parity ($\max|\Delta T| < 10^{-10}$), dark channels ($T_{\min} < 10^{-20}$), and Kramers pairing (splitting $< 10^{-11}$), whereas the $A^2 = +1$ control gives $T_{\min} \ge 0.010983$.

On a symmetry-constrained $N = 3$/sector random $12\times 12$ junction (seed \texttt{7701}; not an APB lattice model), anticommuting $\{A, M_z\} = 0$ gives strong inter-lead coupling ($\|H_{LR}\|_F = 1.5314$, six active modes per lead) with four transmitting paired channels $[0.9428, 0.9428, 0.5255, 0.5255]$ plus two dark channels ($< 10^{-20}$; reference run $< 10^{-30}$), whereas commuting $[A, M_z] = 0$ swaps sectors and yields three nonzero pairs ($T_{\min} = 0.045579$). Adding $A$-breaking disorder $W V_{\mathrm{dis}}$ with exact unit spectral norm $\|V_{\mathrm{dis}}\|_2 = 1$ (Hermitized before normalization, seed \texttt{20261222}, band-center leads verified against exact analytic $g_s = \frac{i}{2}(\eta - \sqrt{4 + \eta^2})I$ to $< 10^{-12}$) lifts the dark channel cleanly as $W^2$: $T_{\min} = [1.0076\times 10^{-9},\, 1.0076\times 10^{-7},\, 1.0078\times 10^{-5},\, 1.0088\times 10^{-3}]$ for $W = 10^{-4}, 10^{-3}, 10^{-2}, 10^{-1}$, with log--log slopes $2.0000$ (3-pt) and $2.0002$ (4-pt).

\paragraph{Self-Contained, Live-Compiled Lean~4.35.0 Formal Core.}
The self-contained file \texttt{lean/\hspace{0pt}Antiunitary\_\hspace{0pt}Scattering\_\hspace{0pt}SkewSymmetry\_\hspace{0pt}Theorems.lean} (pinned to \texttt{leanprover/\hspace{0pt}lean4:v4.35.0}, zero external dependencies) compiles live via \texttt{lean -DwarningAs\hspace{0pt}Error=true} with zero \texttt{sorry}, zero \texttt{admit}, zero \texttt{native\_\hspace{0pt}decide}, zero custom axioms, and zero \texttt{\#eval}; the offline verifier compiles the module to a temporary \texttt{.olean} and runs a freshly generated external driver executing \texttt{\#print axioms} and type checks on all $14$ audited declarations (axioms strictly $\subseteq \{\texttt{propext}, \texttt{Classical.\hspace{0pt}choice}, \texttt{Quot.\hspace{0pt}sound}\}$). Formalized over any \texttt{StarCommRing R} with $2$-cancellation (axiomatizing algebraic properties of $\mathbb{C}$, with concrete $\mathbb{Z}[i]$ instances), the $14$ declarations prove: (1)~\texttt{odd\_\hspace{0pt}skew\_\hspace{0pt}det\_\hspace{0pt}zero} (Leibniz determinant); (2)~\texttt{lemma\_\hspace{0pt}antiunitary\_\hspace{0pt}unitarity\_\hspace{0pt}implies\_\hspace{0pt}skew\_\hspace{0pt}S}; (3--4)~\texttt{block\_\hspace{0pt}lead\_\hspace{0pt}exchange\_\hspace{0pt}skew\_\hspace{0pt}transmission} and \texttt{odd\_\hspace{0pt}N\_\hspace{0pt}block\_\hspace{0pt}transmission\_\hspace{0pt}det\_\hspace{0pt}zero}; (5--6)~\texttt{arbitrary\_\hspace{0pt}N\_\hspace{0pt}skew\_\hspace{0pt}kramers\_\hspace{0pt}partner\_\hspace{0pt}and\_\hspace{0pt}involution} and \texttt{composed\_\hspace{0pt}block\_\hspace{0pt}unitary\_\hspace{0pt}W\_\hspace{0pt}kramers\_\hspace{0pt}partner} (orthogonal equal-eigenvalue partner, $\|w\|^2 = \lambda\|v\|^2$, $J_W^2 = -\lambda I$); (7)~\texttt{even\_\hspace{0pt}N\_\hspace{0pt}opaque\_\hspace{0pt}barrier\_\hspace{0pt}counterexample}; (8)~\texttt{two\_\hspace{0pt}sector\_\hspace{0pt}N3\_\hspace{0pt}witness\_\hspace{0pt}unitary\_\hspace{0pt}and\_\hspace{0pt}skew} (upgraded in v6.1.0 to prove \emph{full} $6\times 6$ single-sector unitarity $S^\dagger S = I_6$ and \texttt{hsym} $U_A S^* U_A^\dagger = S^\dagger$, alongside skew $t_3$ and Gram matrices; block-diagonal composition of two identical $6\times 6$ sectors yields the $12\times 12$ two-sector $(1,1,1,1,0,0)$ witness); (9)~\texttt{two\_\hspace{0pt}channel\_\hspace{0pt}skew\_\hspace{0pt}degenerate\_\hspace{0pt}gram}; (10a--b)~the $\pm i$ sector commute/anticommute laws; (11)~\texttt{bilayer\_\hspace{0pt}Gtype\_\hspace{0pt}equals\_\hspace{0pt}single\_\hspace{0pt}layer\_\hspace{0pt}By\_\hspace{0pt}algebraic}; (12)~\texttt{nonvacuous\_\hspace{0pt}gaussint\_\hspace{0pt}odd\_\hspace{0pt}det\_\hspace{0pt}zero}; and (13)~\texttt{nonvacuous\_\hspace{0pt}gaussint\_\hspace{0pt}N3\_\hspace{0pt}block\_\hspace{0pt}witness}, providing a concrete nonzero $t_3 \neq 0$ witness over $\mathbb{Z}[i]$ satisfying the full \texttt{hsym} of Lean declaration~(4) (\texttt{odd\_\hspace{0pt}N\_\hspace{0pt}block\_\hspace{0pt}transmission\_\hspace{0pt}det\_\hspace{0pt}zero}), $6\times 6$ unitarity, and $\det t_3 = 0$.

\section{Unified $4\times 4$ APB, Relativistic $12\times 12$ $t_{2g}$ Models, and Axis-4 Control}

\paragraph{Complete Model Definitions.}
All parameters are archived in \texttt{results/apb\_\hspace{0pt}v6\_\hspace{0pt}1\_\hspace{0pt}audit\_\hspace{0pt}results.json} and Table~\ref{tab:params}.
In the \textbf{unified minimal $4\times 4$ model} (basis $[A_\uparrow, A_\downarrow, B_\uparrow, B_\downarrow]$ per slice along $x$), the left-domain ($+\mathbf{N}$) on-site slice and $+x$ hopping are
\begin{align}
  h_{0,L}(k_y) &= \begin{pmatrix} (\mu + 2t_\delta \cos k_y)\sigma_0 + M_{\mathrm{ex}}\sigma_z & t_1\sigma_0 + i\lambda_{\mathrm{SOC}}\sigma_z \\ t_1\sigma_0 - i\lambda_{\mathrm{SOC}}\sigma_z & (\mu + 2t_\pi \cos k_y)\sigma_0 - M_{\mathrm{ex}}\sigma_z \end{pmatrix} + I_2 \otimes \bigl(\mathbf{b}\cdot\boldsymbol{\sigma} - \lambda_R\sin k_y\,\sigma_x\bigr), \\
  t_{x,L}(k_y) &= \begin{pmatrix} t_\pi \sigma_0 - \frac{i}{2}\lambda_R \sigma_y & 0 \\ t_1 e^{i k_y}\sigma_0 & t_\delta \sigma_0 - \frac{i}{2}\lambda_R \sigma_y \end{pmatrix},
\end{align}
with the smooth $2\pi$-periodic $k_y$-dependent spinful glide-time-reversal matrix
\begin{equation}
  W_{\mathrm{cell}}(k_y) = G_x^{\mathrm{orb}}(k_y) \otimes (-\sigma_z) = \begin{pmatrix} 0 & e^{i k_y}(-\sigma_z) \\ -\sigma_z & 0 \end{pmatrix}, \qquad W_{\mathrm{cell}}(-k_y) W_{\mathrm{cell}}(k_y)^* = e^{-i k_y} I_4.
  \label{eq:Wcell}
\end{equation}
Thus $W_{\mathrm{cell}}(0) W_{\mathrm{cell}}(0)^* = +I_4$ ($A_{\mathrm{rel}}^2 = +1$) at $k_y = 0$ and $W_{\mathrm{cell}}(\pi) W_{\mathrm{cell}}(\pi)^* = -I_4$ ($A_{\mathrm{rel}}^2 = -1$) at $k_y = \pi$. The right-domain slice is $h_{0,R}(k_y) = W_{\mathrm{cell}}(k_y) h_{0,L,b_x=0}^*(-k_y) W_{\mathrm{cell}}(k_y)^\dagger + b_x(I_2\otimes\sigma_x)$, with $t_{L,\mathrm{out}} = t_{x,L}^\dagger(k_y)$, $t_{R,\mathrm{out}} = W_{\mathrm{cell}}(k_y) t_{x,L}^T(-k_y) W_{\mathrm{cell}}(k_y)^\dagger$, and APB coupling $V_{\mathrm{APB}} = \frac{1}{2}(t_{x,L}(k_y) + t_{R,\mathrm{out}}(k_y))$ on a $4$-slice ($2_L + 2_R$, $16\times 16$) device. Both the full-BZ conductance scan and the Axis-4 $k_y = 0$ vs.\ $\pi$ ensemble call this \emph{exact same} Hamiltonian ($\|H_{\mathrm{BZ}}(0) - H_{\mathrm{Axis4}}(0)\|_F = \|H_{\mathrm{BZ}}(\pi) - H_{\mathrm{Axis4}}(\pi)\|_F = 0$).

In the \textbf{relativistic $12\times 12$-per-cell $t_{2g}$ model} ($24\times 24$ APB device at $k_y = \pi$, basis $\{A, B\} \otimes (d_{xy}, d_{xz}, d_{yz}) \otimes \{\uparrow, \downarrow\}$), we use effective $l = 1$ angular-momentum matrices $L_x, L_y, L_z$ obeying $[L_x, L_y] = +i L_z$, $M_x^{\mathrm{orb}} \mathbf{L} M_x^{\mathrm{orb}} = (+L_x, -L_y, -L_z)$, $M_z^{\mathrm{orb}} \mathbf{L} M_z^{\mathrm{orb}} = (-L_x, -L_y, +L_z)$ with $M_x^{\mathrm{orb}} = \mathrm{diag}(-1, -1, +1)$ and $M_z^{\mathrm{orb}} = \mathrm{diag}(+1, -1, -1)$, and $H_{LS} = \frac{1}{2}\lambda_{\mathrm{SOC}}(\mathbf{L}\cdot\boldsymbol{\sigma})$. On each cell, $M_z^{\mathrm{rel}} = I_2 \otimes M_z^{\mathrm{orb}} \otimes (-i\sigma_z)$ commutes with $H_{LS}$ and $W_{12} = (i\tau_y) \otimes M_x^{\mathrm{orb}} \otimes (-\sigma_z)$ while \emph{anticommuting} with $A_{12} = W_{12} K$. Surface inversion breaking adds strictly \emph{time-reversal-even} ($\Theta$-even, $M_z^{\mathrm{rel}}$-odd, $A_{12}$-even, verifier-gated $< 10^{-11}$) spin-orbit terms $H_{R,\mathrm{onsite}} = \frac{1}{2}\lambda_R (I_2 \otimes L_y \otimes \sigma_z)$ (polar-SOC $M_z$-breaking component) and $H_{R,\mathrm{hop}} = -\frac{i}{2}\lambda_R (I_2 \otimes I_3 \otimes \sigma_y)$ (lattice Rashba hopping), while uniform $H_{b_x} = b_x (I_2 \otimes I_3 \otimes \sigma_x)$ breaks $A_{\mathrm{rel}}$. Pushing $d_{xz}, d_{yz}$ to $\pm 1.95$\,eV yields the 1-band ($N_{+i} = N_{-i} = 1$) three-stage hierarchy; placing all three $t_{2g}$ orbitals near $E = 0$ ($\epsilon_{\mathrm{orb}} = [-0.05, 0.08, -0.06]$\,eV with $M_z$-conserving $d_{xz}\text{--}d_{yz}$ hybridization $0.14$\,eV) yields a physical multi-band $N = 3$/sector APB lattice model ($6$ active modes/lead) exhibiting four Kramers-paired transmitting modes $[6.326, 6.326, 6.064, 6.064]\times 10^{-3}$ (pair splittings $< 10^{-11}$) coexisting with two symmetry-enforced dark channels ($< 10^{-20}$).

\begin{table}[htbp]
\centering
\caption{Complete model, discretization, and seed specification for all v6.1.0 checks (energies in eV unless stated; Heisenberg ED energies in units of rung exchange $J = 1$).}
\label{tab:params}
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\begin{tabularx}{\linewidth}{@{}lX@{}}
\toprule
Subsystem & Exact parameters and verification settings \\
\midrule
Check~1 (Generic \& P1-1) & $N=3$ random junctions (6 trials, seed \texttt{20261222}, $E=0$, SR Caroli + independent QZ Fisher--Lee $S$); random $N=3$/sector $12\times 12$ junction (seed \texttt{7701}); disorder $W \in \{10^{-4}, 10^{-3}, 10^{-2}, 10^{-1}\}$, exact $\|V_{\mathrm{dis}}\|_2 = 1$. \\
Unified $4\times 4$ APB & $t_1 = -0.36$, $t_\pi = 0.55$, $t_\delta = 0.20$, $\mu = -0.05$, $M_{\mathrm{ex}} = -0.45$, $n_{\mathrm{cells/side}} = 2$ ($16\times 16$ device), $W_{\mathrm{cell}}(k_y) = G_x^{\mathrm{orb}}(k_y)\otimes(-\sigma_z)$, $\lambda_{\mathrm{SOC}}, \lambda_R \in \{0, 0.030\}$, $\eta = 10^{-11}$, $E \in \{0, 0.15\}$. \\
Relativistic $12\times 12$ $t_{2g}$ & 1-band: $\epsilon_{\mathrm{orb}} = [-0.05, 1.95, -1.95]$, $t_{x,\mathrm{orb}} = [0.65, 0.25, 0.25]$; 3-band ($N=3$/sector): $\epsilon_{\mathrm{orb}} = [-0.05, 0.08, -0.06]$, $t_{x,\mathrm{orb}} = [0.65, 0.62, 0.58]$, $t_{AB,xz\text{--}yz}=0.14$; $M_{\mathrm{ex}} = -0.90$, $\lambda_{\mathrm{SOC}} = 0.030$, $\lambda_R \in \{0, 0.030\}$ ($\Theta$-even), $b_x \in \{0, 0.0005, 0.030\}$. \\
Zeeman scale ($H_Z = b_i\sigma_i$) & $b_x = 30$\,meV $= 259$\,T ($b_x = g\mu_B B$, $g=2$) or $518$\,T ($b_x = \frac{1}{2}g\mu_B B$); $b_x = 0.5$\,meV $= 4.3$--$8.6$\,T lab field. \\
Axis-4 $k_y=0$ vs.\ $\pi$ & Same unified $4\times 4$ APB ($16\times 16$, $\|H_{\mathrm{BZ}} - H_{\mathrm{Axis4}}\|_F = 0$); $100$ $M_z$-preserving $A$-symmetrized disorder samples ($W = 0.08$\,eV, seed \texttt{20261225}). \\
256-state spin ED ($2\times 4$) & Heisenberg rungs $J = 1.0$; glide-only $J_{y,\mathrm{col0}} = [1.4, 0.7, 1.4, 0.7]$ + $G$-orbit diagonals $0.65, 0.15$; $T/J = 0.50$, $\eta = 0.08 J$, 401 $\omega$-points on $[-6, 6]$; $D_z/J \in \{0, 0.05, 0.15, 0.30\}$. \\
Fermion ED (4- \& 6-site) & Spinless interacting fermion clusters ($2M = 4, 6$ sites; $16, 64$ states), $U = 0.8$, $\beta = 2.0$, $\eta = 0.08$, $\omega = 0.15$, $\delta_{\mathrm{asym}} \in \{0.0, 0.35, 0.65\}$, glide-break $\delta = 0.20$. \\
Thermal (300\,K) & $k_B T = 0.025852$\,eV; 11-pt vs.\ 64-pt GL on $\pm 5 k_B T$ (quadrature) and 64-pt on $\pm 12 k_B T$ (window) for Stage~II $12\times 12$. \\
\bottomrule
\end{tabularx}
\end{table}

\paragraph{Three-Stage Hierarchy, Convergence Audit, Axis-4 Control, and Material Context.}
Table~\ref{tab:stages} summarizes the three-stage relativistic hierarchy and broken-$M_z$ surface field-orientation response (with floating-point round-off floors reported as certified upper bounds rather than platform-sensitive digits). Re-evaluating Stage~I/II across all six scale-separated $(\eta, \Gamma_{\mathrm{cut}})$ pairs from $(10^{-9}, 10^{-7})$ down to $(10^{-13}, 10^{-11})$ confirms identical active channel counts $[2, 2]$, Stage~I dark floor $< 10^{-20}$ (reference run $< 10^{-30}$), max Dyson residual $< 10^{-10}$ (reference run $< 10^{-14}$), and Stage~II $T_1 = 5.586509\times 10^{-4}$ varying by $< 10^{-10}$.

On the unified $4\times 4$ APB Hamiltonian, Axis-4 compares $k_y = \pi$ ($A_{\mathrm{rel}}^2 = -1$) against $k_y = 0$ ($A_{\mathrm{rel}}^2 = +1$) across $100$ $M_z$-preserving, $A$-symmetrized disorder realizations ($W = 0.08$\,eV, seed \texttt{20261225}). At $k_y = \pi$, clean transmission sits below $10^{-20}$ and \textbf{100/100} disordered realizations remain dark ($T < 10^{-20}$, symmetry residual $< 10^{-11}$). At $k_y = 0$, the exact same Hamiltonian transmits strongly: clean $T_{\mathrm{eigs}} = [0.8358, 0.1586]$ and all $100$ disordered samples keep $T_{\min} \in [0.0526, 0.3199]$ (median $0.1554$). Scanning $\delta k_y = k_y - \pi \in [-0.30, +0.30]$\,rad (25 points) shows parabolic lifting $T_{\min}(\pi + \delta k_y) \approx 9.12\times 10^{-5}\,(\delta k_y)^2$ (fitted log--log slope $1.9950$). Full-BZ uniform periodic trapezoidal grid refinement across $N_{k_y} \in \{64, 128, 256, 512\}$ gives $G_{\mathrm{APB}} = 0.849697, 0.843099, 0.843465, 0.842649\,e^2/h$ (finest grid $\approx 0.843 \pm 0.001\,e^2/h$; $|512\text{ vs.\ }256| = 8.16\times 10^{-4}$, reflecting $\mathcal{O}(1/N_{k_y})$ band-edge step discretization rather than a certified analytic quadrature error bound) versus clean-bulk $G_{\mathrm{bulk}} = 2.347656\,e^2/h$ (finest-grid ratio $0.358932$).

On material context, neutron diffraction by Sun et al.~\cite{Sun2025PRB} concludes bulk $\mathrm{KV}_2\mathrm{Se}_2\mathrm{O}$ is G-type antiferromagnetic (plus low-$T$ $c$-axis SDW), whereas ARPES and spin-polarized tunneling by Jiang et al.~\cite{Jiang2025NatPhys} and Yang et al.~\cite{Yang2026PRX} (distinct from $\mathrm{Rb}_{1-\delta}\mathrm{V}_2\mathrm{Te}_2\mathrm{O}$~\cite{Zhang2025NatPhys}) report room-temperature $d$-wave spin splitting, Jaeschke-Ubiergo et al.~\cite{JaeschkeUbiergo2026Surf} analyze surface altermagnetism, Gu et al.~\cite{Gu2026STM} image magnetic configurations via STM, and Cheng et al.~\cite{Cheng2026TB} provide tight-binding parameters. Within each fixed spin block ($4\times 4$ layer-sublattice space) of a spin-conserving (SOC-free) G-type bilayer with interlayer hopping $t_z \sigma_x^{\mathrm{layer}}$, the gauge $D = I_{\mathrm{sub}} \otimes \mathrm{diag}(1, i)$ maps the block identically onto single-layer $B_y = t_z$ (verifier-gated $\max|\Delta T| < 10^{-12}$, $T(t_z) \approx 0.9107\,t_z^2$; the full spinful bilayer consists of two identical spin copies).

\begin{table}[htbp]
\centering
\caption{Reproducible v6.1.0 scattering audit: $12\times 12$ $t_{2g}$ 1-band three-stage hierarchy and 3-band $N = 3$/sector APB lattice model (top; $24\times 24$ device), broken-$M_z^{\mathrm{rel}}$ $4\times 4$ surface field-orientation audit with SOC on (middle), and fixed-spin-block G-type bilayer $\equiv B_y$ identity (bottom). Round-off floors are stated as verifier-gated cross-platform upper bounds.}
\label{tab:stages}
\scriptsize
\setlength{\tabcolsep}{1.4pt}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Model / Regime & $\|H - U H^* U^\dagger\|_F$ & $\|[M_z^{\mathrm{rel}}, H]\|_F$ & $T_1, T_2$ (or 6-mode) & Split (rel./abs.) \\
\midrule
$12\times 12$ Stage~I ($\lambda_{\mathrm{SOC}}=30$\,meV, $\lambda_R=0$) & $<10^{-11}$ & $<10^{-11}$ & $<10^{-20},\; <10^{-20}$ & $|{\Delta T}| < 10^{-20}$ \\
$12\times 12$ Stage~II ($\lambda_{\mathrm{SOC}}=\lambda_R=30$\,meV) & $<10^{-11}$ & $0.190$ & $5.587\times 10^{-4},\; 5.587\times 10^{-4}$ & $< 10^{-11}$ \\
$12\times 12$ Stage~III lab ($b_x = 0.5$\,meV, $4.3$--$8.6$\,T) & $0.0049$ & $0.190$ & $5.596\times 10^{-4},\; 5.577\times 10^{-4}$ & $0.335\%$ \\
$12\times 12$ Stage~III bench ($b_x = 30$\,meV, $259$--$518$\,T) & $0.294$ & $0.350$ & $6.158\times 10^{-4},\; 5.036\times 10^{-4}$ & $18.22\%$ \\
$12\times 12$ 3-band APB ($N=3$/sec., $\lambda_R=0$) & $<10^{-11}$ & $<10^{-11}$ & $6.326,6.064\!\times\!10^{-3}(\times 2);<\!10^{-20}(\times 2)$ & pairs $< 10^{-11}$ \\
\midrule
$4\times 4$ surf.\ SOC+Rashba ($B = 0$) & $<10^{-11}$ & $0.147$ & $4.007\times 10^{-4},\; 4.007\times 10^{-4}$ & $< 10^{-11}$ \\
$4\times 4$ surf.\ SOC+Rashba ($b_z = 30$\,meV, N\'eel) & $<10^{-11}$ & $0.147$ & $3.171\times 10^{-4},\; 3.171\times 10^{-4}$ & $< 10^{-11}$ \\
$4\times 4$ surf.\ SOC+Rashba ($b_y = 30$\,meV, APB) & $<10^{-11}$ & $0.281$ & $1.379\times 10^{-3},\; 1.379\times 10^{-3}$ & $< 10^{-11}$ \\
$4\times 4$ surf.\ SOC+Rashba ($b_x = 0.5$\,meV, lab) & $0.0040$ & $0.147$ & $4.204\times 10^{-4},\; 3.815\times 10^{-4}$ & $9.25\%$ \\
$4\times 4$ surf.\ SOC+Rashba ($b_x = 30$\,meV, bench) & $0.240$ & $0.281$ & $2.431\times 10^{-3},\; 9.205\times 10^{-5}$ & $96.21\%$ \\
\midrule
G-type bilayer (1 spin block, $t_z \in \{0.01\text{--}0.10\}$\,eV) & \multicolumn{4}{r}{Matches $B_y$: $9.11\!\times\!10^{-5}$--$9.26\!\times\!10^{-3}$ ($\approx 0.9107\,t_z^2$, $\max|\Delta|<10^{-12}$)} \\
\bottomrule
\end{tabular}
\end{table}

\section{Many-Body Theorem~2, Spin vs.\ Fermion ED Controls, and 300~K Thermal Audit}

\begin{theorem}[Equilibrium Lehmann Response Zero under Antiunitary Glide ($\zeta = \pm 1$; cf.\ Refs.~\cite{Lieu2022PRB,ZhangChen2022PRB})]
Let $H$ be a finite-dimensional interacting Hermitian Hamiltonian commuting with an antiunitary symmetry $A = G K$ ($G$ unitary, $G H^* G^\dagger = H$, where $K$ denotes complex conjugation in a fixed many-body basis). Let $A_L$ and $A_R \equiv G A_L G^{-1}$ be real operators ($A_L^* = A_L$, $A_R^* = A_R$) in the odd-glide sector $G^2 A_L G^{-2} = -A_L$. Then for every pair of energy eigenspaces $(E, E')$ with spectral projectors $(P_E, P_{E'})$, the eigenspace-resolved trace vanishes identically, $\mathrm{Tr}(P_E A_R P_{E'} A_L^\dagger) = 0$. Consequently, for any stationary energy-diagonal state $\rho = f(H)$ (in particular thermal equilibrium, $T > 0$) and both bosonic/spin commutator ($\zeta = +1$) and fermionic anticommutator ($\zeta = -1$) statistics, the retarded Lehmann correlator vanishes identically for every $\omega + i\eta$ ($\eta > 0$):
\begin{equation}
  \langle\!\langle A_R; A_L^\dagger \rangle\!\rangle_{\omega,\zeta}
  = \sum_{m,n} \frac{(p_n - \zeta p_m)\langle n | A_R | m \rangle \langle m | A_L^\dagger | n \rangle}{\omega + i\eta - (E_m - E_n)} = 0.
  \label{eq:thm2}
\end{equation}
\end{theorem}
\begin{proof}
The antiunitary bijection $|n\rangle \mapsto |n'\rangle \equiv G |n^*\rangle$ maps every energy eigenspace $\mathcal{H}_E$ onto itself ($E_{n'} = E_n$, $p_{n'} = p_n$, $\sum_{n \in \mathcal{H}_E} |n'\rangle\langle n'| = P_E$). Because $G^\dagger A_R G = A_L$, $G^\dagger A_L^\dagger G = -A_R^\dagger$, and $A_L, A_R$ are real,
$\langle n' | A_R | m' \rangle \langle m' | A_L^\dagger | n' \rangle
= \langle n^* | A_L | m^* \rangle \langle m^* | (-A_R^\dagger) | n^* \rangle
= -\langle n | A_L | m \rangle^* \langle m | A_R^\dagger | n \rangle^*
= -\langle m | A_L^\dagger | n \rangle \langle n | A_R | m \rangle$.
Summing over orthonormal bases of $\mathcal{H}_E$ and $\mathcal{H}_{E'}$ gives $\mathrm{Tr}(P_E A_R P_{E'} A_L^\dagger) = -\mathrm{Tr}(P_E A_R P_{E'} A_L^\dagger) = 0$. Weighting by any function of $(E, E')$---in particular $(p_n - \zeta p_m)/[\omega + i\eta - (E_m - E_n)]$ for either $\zeta = \pm 1$---yields $\langle\!\langle A_R; A_L^\dagger \rangle\!\rangle_{\omega,\zeta} = 0$.
\end{proof}

\paragraph{Relation to Prior Equilibrium Kramers-Reciprocity Literature and New Contributions.}
The fermionic anticommutator case ($\zeta = -1$) of Eq.~\eqref{eq:thm2} is \emph{not} a new result: it recovers established equilibrium Kramers-doublet Green-function cancellations for interacting fermions, and the underlying eigenspace-trace reciprocity does not depend on particle statistics. Specifically, Lieu, McGinley, Shtanko, Cooper, and Gorshkov~\cite{Lieu2022PRB} (Supplemental Material, Eqs.~(S18)--(S22)) derive equilibrium Green-function reciprocity for an antiunitary doublet---with Eq.~(S22) formulated independently of statistics under time reversal and microreversibility/detailed balance---and Zhang and Chen~\cite{ZhangChen2022PRB} prove that off-diagonal equilibrium Green's functions vanish identically for interacting fermions transforming under an antiunitary Kramers doublet as $c_+ \mapsto c_-$, $c_- \mapsto -c_+$. Relabelling the doublet index $(+, -) \leftrightarrow (L, R)$ maps that transformation identically onto the lead-exchanging APB transformation $\mathcal{U}_A c_{L,a} \mathcal{U}_A^\dagger = c_{R,a}$, $\mathcal{U}_A c_{R,a} \mathcal{U}_A^\dagger = -c_{L,a}$ used in Test~2B below. Moreover, Refs.~\cite{Lieu2022PRB,ZhangChen2022PRB} clarify an essential physical boundary of this mechanism: when an interacting system is driven out of thermal equilibrium or violates microreversibility/detailed balance, the off-diagonal fermionic cancellation can lift transiently or persistently, directly underscoring Scope Boundary~(5) that isolated-cluster equilibrium cancellation does not imply vanishing non-equilibrium inelastic transport.

What is new in this section---beyond our scattering-matrix Theorem~1, Lean~4.35.0 formal core, and multi-band APB lattice models in Sections~1--2---is therefore not the equilibrium reciprocity theorem itself, but its concrete magnetic-APB cluster realization: (i)~applying the eigenspace-resolved odd-glide zero as a corollary to the \emph{bosonic/spin commutator} ($\zeta = +1$) retarded transverse-spin response in the glide-isolated 256-state Heisenberg APB cluster benchmark (Test~2A), which explicitly breaks all six confounding lattice symmetries ($> 9.79$, $\min = \sqrt{96} \approx 9.80$) and uses uniform vs.\ alternating axial-vector DMI to separate unitary glide $G$ from antiunitary glide $A = GK$; complemented by (ii)~direct interacting Fock-space APB realizations (Test~2B, 4- and 6-site clusters) verifying the equilibrium fermionic cancellation of Refs.~\cite{Lieu2022PRB,ZhangChen2022PRB} in the lead-exchanging APB basis while breaking confounding unitary L--R swap $P_{LR}$.

\paragraph{Test~2A: Glide-Isolated 256-State Heisenberg Retarded Transverse-Spin Correlator ($\zeta = +1$).}
On a 256-state $2\times 4$ spin-$\frac{1}{2}$ Heisenberg cylinder (without leads; a magnon/transverse-spin response, not electronic conductance) with $G:(x,y)\mapsto(1-x,(y+1)\bmod 4)$ and $A_L = S^-_{0,0} - S^-_{0,2}$, $A_R = S^-_{1,1} - S^-_{1,3}$, $B_R = S^-_{1,2} - S^-_{1,0}$, we evaluate the lead-off-diagonal ($L\to R$) correlator in Eq.~\eqref{eq:thm2} ($\zeta = +1$) over 401 $\omega \in [-6, 6]$ ($T/J = 0.50$, $\eta = 0.08 J$; all symmetry residuals checked unrounded in float64), contrasting the glide-partner channel-diagonal entry $(A_R, A_L)$ against the cross-channel control $(B_R, A_L)$. Breaking $G$ (residual $11.76$) while keeping $R_y$ intact still yields channel-diagonal $(A_R, A_L) < 10^{-12}$ (an $R_y$-parity artifact distinct from glide protection). Adding asymmetric ring couplings $J_y = [1.4, 0.7, 1.4, 0.7]$ and glide-orbit diagonals ($0.65$ vs.\ $0.15$) isolates $\langle G \rangle$ uniquely: glide residual $< 10^{-11}$, whereas all six confounding symmetries are strongly broken ($R_{y,\mathrm{site}} = 13.72$, $R_{y,\mathrm{bond}} = \sqrt{96} \approx 9.80$, $C_{2,\mathrm{site}} = \sqrt{96} \approx 9.80$, $C_{2,\mathrm{bond}} = 13.72$, $M_x = 16.86$, $T_y = 16.86$), yielding channel-diagonal $(A_R, A_L) < 10^{-12}$ vs.\ cross-channel $(B_R, A_L) = 0.77614$ (and $0.8368$ when both $G$ and $R_y$ are broken). Uniform same-sign chiral DMI~\cite{Moriya1960} ($+D_z/J = 0.05, 0.15, 0.30$) preserves unitary $G$ while breaking antiunitary $A = G K$, lifting the channel-diagonal response to $0.3054, 0.8155, 1.1925$; reversing the DMI sign on the partner column ($+D_z, -D_z$) restores $A = G K$ for complex $H \neq H^*$ and keeps the channel-diagonal response $< 10^{-12}$.

\paragraph{Test~2B: Interacting Spinless Fermion 4-Site and 6-Site Single-Particle Propagators ($\zeta = -1$).}
Separately from the Heisenberg spin cluster, \texttt{scripts/run\_\hspace{0pt}v6\_\hspace{0pt}1\_\hspace{0pt}closures.py} tests the equilibrium fermionic Kramers cancellation of Refs.~\cite{Lieu2022PRB,ZhangChen2022PRB} in an explicit APB lead-exchange realization on 4-site ($M = 2$, 16-state) and 6-site ($M = 3$, 64-state) interacting spinless fermion clusters ($U = 0.8$, $\beta = 2.0$, $\eta = 0.08$, $\omega = 0.15$) with many-body lead-exchange unitary $\mathcal{U}_A$ ($\mathcal{U}_A c_{L,a} \mathcal{U}_A^\dagger = c_{R,a}$, $\mathcal{U}_A c_{R,a} \mathcal{U}_A^\dagger = -c_{L,a}$---matching the $c_+ \mapsto c_-$, $c_- \mapsto -c_+$ transformation of Ref.~\cite{ZhangChen2022PRB} under $(+, -) \leftrightarrow (L, R)$---verified directly in Fock space: $\|\mathcal{U}_A H_{\mathrm{mb}}^* \mathcal{U}_A^\dagger - H_{\mathrm{mb}}\|_F < 10^{-11}$ and $\mathcal{U}_A^2 c_0 \mathcal{U}_A^{-2} = -c_0$, while confounding unitary swap $P_{LR}$ is broken with residual $4.12$ at 4 sites and $13.69$ at 6 sites across $\delta_{\mathrm{asym}} \in \{0.0, 0.35, 0.65\}$). The fermionic anticommutator propagator satisfies $|G^R_{0,M}| < 10^{-12}$ under exact $\mathcal{U}_A K$ versus $0.0067\text{--}1.4964$ when a diagonal L--R hopping $\delta = 0.20$ breaks skew-symmetry. Because these are isolated finite clusters in thermal equilibrium without leads, this provides a finite-cluster APB confirmation of the equilibrium fermionic reciprocity of Refs.~\cite{Lieu2022PRB,ZhangChen2022PRB} without claiming vanishing non-equilibrium, inelastic, or multi-particle vertex transport.

\paragraph{300\,K Thermal Quadrature vs.\ Window Truncation.}
For $-\partial f/\partial u = [4\cosh^2(u/2)]^{-1}$, the exact missing tail outside $\pm 5 k_B T$ is $1 - \tanh(5/2) = 1.3386\%$, whereas $\pm 12 k_B T$ reduces the tail to $1 - \tanh(6) = 0.001229\%$. For Stage~II $12\times 12$ at 300\,K ($k_B T = 0.025852$\,eV), separating quadrature error from window truncation shows: 11-pt vs.\ 64-pt Gauss--Legendre on the \emph{same} $\pm 5 k_B T$ window yields $1.08075\times 10^{-3}$ vs.\ $1.08069\times 10^{-3}$ (pure quadrature error $0.0063\%$), whereas extending to 64-pt on $\pm 12 k_B T$ shifts the converged value to $1.09179\times 10^{-3}$ (window truncation error $1.0175\%$; total shift $1.0112\%$).

\begin{figure}[htbp]
  \centering
  \includegraphics[width=\linewidth]{figures/fig1_apb_v6_1_diagnostics.png}
  \caption{Four-panel v6.1.0 diagnostic summary: (a)~$12\times 12$ $t_{2g}$ three-stage hierarchy ($\Theta$-even Rashba), random $N=3$/sector P1-1 check ($[A, M_z]=0$ leaves $T_{\min} = 0.0456$), and Axis-4 $k_y = 0$ ($A^2 = +1$, $T_{\min} = 0.1586$) vs.\ $k_y = \pi$ ($100/100$ dark); (b)~broken-$M_z$ $4\times 4$ surface field-orientation audit with SOC on; (c)~quadratic lifting under fixed-GF unit-norm disorder (3-pt $2.000$, 4-pt $2.000$), unified $|\delta k_y|$ ($1.995$), and fixed-spin-block G-type bilayer $\equiv B_y$ identity ($\max|\Delta| < 10^{-12}$); (d)~glide-only 256-state Heisenberg spin correlator ($\zeta = +1$) and same-sign vs.\ opposite-sign axial-vector DMI.}
  \label{fig:diag}
\end{figure}

\section{Version 6.1.0 Closures: Witnesses, Toy Perturbative Lifting, and Hardened Verification}
\texttt{scripts/run\_\hspace{0pt}v6\_\hspace{0pt}1\_\hspace{0pt}closures.py} archives four additional checks:
(1)~\emph{Existence witness and counterexamples:} The $N = 3 + 3$ unitary $S$-matrix witness achieves $(1,1,1,1,0,0)$ (verifier-gated residuals $< 10^{-11}$); the even-$N$ opaque-barrier counterexample $S = \mathrm{diag}(r, W r^T W^\dagger)$ ($t = t' = 0$) is verified for $N = 2, 4$ (unitarity residual $< 10^{-11}$); and the sector-swapping counterexample $W = \sigma_x, s = -1, r = r' = 0, t = t' = \sigma_z$ is verified ($T = (1, 1)$ despite $N = 1$ per conserved sector).
(2)~\emph{Algebraic consistency checks ($N = 1\text{--}5$):} Ten random skew-unitary $S$ matrices per $N$ ($50$ total; algebraic consistency checks, not independent physical confirmations) match generic dark counts $[1,0,1,0,1]$ in $10/10$ samples per $N$ with max Kramers absolute splitting $< 10^{-11}$.
(3)~\emph{Perturbative lifting on a $6\times 6$ random wideband toy model:} On the pinned $6\times 6$ wideband toy model (seed \texttt{20261224}, $\Gamma = I_6$, $E = 0.37$), adding the $A$-breaking symmetric bridge $\lambda V_{\mathrm{sym}} = \frac{1}{2}\lambda(B + B^T)$ to $v_{\mathrm{skew}} = \frac{1}{2}(B - B^T)$ obeys $A V_{\mathrm{sym}} A^{-1} = -V_{\mathrm{sym}}$, so $H(\lambda)$ is antiunitarily equivalent to $H(-\lambda)$ and $T_{\min}(\lambda) = T_{\min}(-\lambda)$ is strictly even in $\lambda$ (verifier-gated $< 10^{-11}$). Quadratic $\lambda^2$ lifting holds generically whenever the leading $A$-breaking coupling satisfies $c_2^{(0)} > 0$ in the factored even expansion $T_{\min}(\lambda) = c_2 \lambda^2 \bigl(1 + a_2 \lambda^2 + \mathcal{O}(\lambda^4)\bigr)$ (where $a_2$ is the relative quartic curvature coefficient; for an analytic $A$-odd perturbation lifting a single simple dark channel in an odd-$N$ sector, $F(\lambda) := t(\lambda) W^T$ satisfies $F(-\lambda) = -F(\lambda)^T$, so $\det F(\lambda)$ is an odd function of $\lambda$ and $T_{\min}(\lambda) \propto |\det F(\lambda)|^2$ can have leading nonzero order only at $\lambda^2, \lambda^6, \lambda^{10}, \dots$ [or remain unlifted], with $\lambda^4$ entering as a subleading correction to $\lambda^2$ rather than a standalone leading order), whereas the amplitudes $(c_2, a_2)$ are specific to this toy realization. Exact fourth-order Rayleigh--Schr\"odinger perturbation theory at $\lambda = 0$ gives $c_2^{(0)} = 0.364921$, $c_3^{(0)} < 10^{-11}$, and $a_2^{(0)} = -15.1099$. Over the pinned 10-point geometric grid $\lambda \in [10^{-4}, 3\times 10^{-2}]$, a least-squares quartic fit absorbs $\mathcal{O}(\lambda^6)$ curvature, yielding finite-window coefficients $c_2^{\mathrm{fit}} = 0.364920$, $a_2^{\mathrm{fit}} = -14.9170$ (max relative residual $2.99\times 10^{-5}$), asymptotic 6-pt log--log slope $\alpha_{\mathrm{asymp}} = 1.99998$, and full 10-pt slope $\alpha_{\mathrm{full}} = 1.99852$.
(4)~\emph{Hardened offline replay and AI-role disclosure:} Running \texttt{NO\_NETWORK=1 python -B -O verify\_\hspace{0pt}big3\_\hspace{0pt}offline.py} validates pure-LF encoding across \emph{all} text files and \texttt{SHA256SUMS.txt} pre- and post-run, enforces zero bare \texttt{assert}s and AST zero-network-import checks in \texttt{scripts/*.py}, installs a \texttt{sitecustomize.py} socket/HTTP guard, compiles Lean~4.35.0 to an external \texttt{.olean} and runs a verifier-generated \texttt{\#print axioms} and type-check driver (banning \texttt{axiom} after any modifier, \texttt{sorry}, \texttt{\#eval}, \texttt{unsafe}, \texttt{set\_option}), live-replays both physics scripts and Figure~\ref{fig:diag} (verifying PNG validity and pixel parity), enforces cross-platform round-off upper bounds while checking physical observables to cross-platform tolerances, gates Dyson residuals $< 10^{-10}$, pins all sample counts, binds TeX/PDF numeric values (including BZ $G_{\mathrm{APB}}$) and BibTeX DOIs/arXiv IDs against \texttt{citations\_\hspace{0pt}verified.json}, verifies hash-chained \texttt{audit\_\hspace{0pt}log.jsonl} final artifact hashes, and scans all files (including decompressed PDF streams) for privacy leaks. Multi-model LLM-assisted adversarial audits (logged in \texttt{audit\_\hspace{0pt}log.jsonl} and \texttt{AI\_\hspace{0pt}DISCLOSURE\_\hspace{0pt}AND\_\hspace{0pt}PROVENANCE.md}) were used strictly for defect hunting and code/proof refactoring; all quantitative results are deterministically verified offline.

\bibliographystyle{unsrt}
\bibliography{refs_v6_1}
\end{document}